\documentclass{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\eps}{\varepsilon}

\newcommand{\floor}[1]{\lfloor#1\rfloor}
\newcommand{\ceil}[1]{\lceil#1\rceil}
\newcommand{\U}{U_0}
\newcommand{\degc}{^\circ}
\newcommand{\fat}{f_{\rm fat}}
\newcommand{\low}{\mathcal A}
\newcommand{\pos}[1]{\left[#1\right]_+}

\title{\textbf{How Far Does Excess Degree Propagate in a Matchstick Graph?}}
\author{Zixuan Ye}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
In a matchstick graph of minimum degree four, the excess degrees above four can be routed along edge-disjoint paths to distinct triangular faces, with four additional units per component. Counting the edges of successive filled neighbourhoods gives a lower bound of $(4\cdot3^{1/4}/(3\sqrt\pi))k^{3/2}-2k-O(\sqrt k)$ edges in the presence of two vertices of degree at least $k$. At degree eleven we use a different constraint. A small angle on the boundary can be copied to a high-degree vertex by a rhombus, but the triangles beside it impose angle requirements at both ends. We prove that a matchstick graph with degree set $\{4,11\}$ has at least $111$ edges, and at least $115$ if a component containing a vertex of degree eleven has only triangles and quadrilaterals as bounded faces. One finite check of integer parameters, using rational arithmetic, completes the latter two bounds.
\end{abstract}
{\small\tableofcontents{}}

\section{Introduction}
A \emph{matchstick graph} is a finite simple graph supplied with a plane straight-line drawing with distinct vertices and unit edges. Edges meet only at common endpoints and no vertex lies inside an edge. Nonadjacent vertices need not be separated by a unit distance. Write $M_{4,k}$ for the minimum number of edges among such graphs with degree set exactly $\{4,k\}$, taking the minimum to be infinity if the class is empty. We do not assume connectivity.

The constructions of Winkler, Dinkelacker and Vogel \cite{WDV} illustrate how a few vertices of high degree can be accommodated by large assemblies of vertices of degree four. For $k=11$ their Figure 13 reports 382 vertices and 771 edges. We use this construction for context only. Our aim is to bound the size required by the geometry, without assumptions on the symmetry, connectivity or method of construction. Kurz and Pinchasi \cite{KP} use the area of triangular faces and the outer perimeter in studying regular matchstick graphs. The comparison becomes local here. A set of vertices that does not enclose enough area for the triangles demanded by its degrees has to send edges across its boundary.

\begin{theorem}\label{asymp}
If a matchstick graph of minimum degree four contains two distinct vertices of degree at least $k$, its number of edges satisfies
\[
 m\ge \frac{4\cdot3^{1/4}}{3\sqrt\pi}k^{3/2}-2k-O(\sqrt k).
\]
This applies in particular to $M_{4,k}$ for odd $k\ge5$. For two such vertices at distance $o(\sqrt k)$ the leading coefficient in the lower bound increases by a factor $\sqrt2$.
\end{theorem}
The proof gives finite sums and a lower bound on the distance reached by the graph. Its main step is to count the edges leaving a neighbourhood twice, first by Euler's formula and then by examining the degrees on its outer walk. A separate flow theorem identifies the triangles that can receive the excess.

\begin{theorem}\label{eleven}
Every component containing a vertex of degree eleven in a matchstick graph with degree set $\{4,11\}$ has at least $111$ edges. If all bounded faces of this component, drawn alone, have length three or four, it has at least $115$ edges. In particular $M_{4,11}\ge111$. A graph in this class with fewer than $115$ edges must be connected, have exactly two vertices of degree eleven and a bounded face of length at least five, and have $(n,m)=(52,111)$ or $(53,113)$.
\end{theorem}

At small degrees neighbourhood area alone allows too many triangles. We instead ask how an outer polygon can turn through a full revolution. Degree four leaves little freedom for a convex corner. Often its turn comes from a thin rhombus between two triangles. Tracing either triangle relates the angle at that corner to angles at a neighbouring boundary vertex and at the opposite corner of the rhombus. The cancellation in Lemma~\ref{trace} makes this information additive and gives a restriction even when the perimeter is unknown. For faces of lengths three and four, simultaneous rounding to six directions gives an additional area constraint. It requires only closure of the face vectors, even when the rounded drawing overlaps.

Sections~\ref{routing} and \ref{layers} are independent of computation. For Theorem~\ref{eleven}, Sections~\ref{initial}--\ref{flat} derive necessary conditions and Section~\ref{check} gives the finite verification. The single accompanying file \texttt{degree\_certificate.py} checks arithmetic implications, including two area comparisons used to simplify the outer walk. It does not enumerate plane graphs or search for coordinates.

\section{Cuts and routes to triangles}\label{routing}
Let $G$ have minimum degree at least four. Write $\U=\sqrt3/4$ for the area of an equilateral unit triangle. Such a triangle in $G$ is always facial. A vertex strictly inside the triangle would have distance strictly less than one to every point of the closed triangle, and could not send an edge outside it.

For $S\subseteq V(G)$ write $D(S)$ for the size of the edge cut and put $K(S)=\sum_{v\in S}(\deg_G(v)-4)$. Consider the $c$ components of the induced subgraph $G[S]$ separately. Sum their outer lengths to get $b$, their bounded triangle counts to get $T$, and $k-4$ over bounded faces of length $k\ge5$ to get $H$. Boundary walks count edge sides with multiplicity, so a bridge contributes twice and an isolated vertex has outer length zero. Then
\begin{equation}\label{cut}
 D(S)=K(S)+4c+b-T+H.
\end{equation}
Indeed $D(S)-K(S)=4|S|-2|E(G[S])|$, and summing face lengths and applying Euler's formula gives the identity. Each counted triangle is also a face of $G$.

\begin{theorem}\label{flow}
Prescribe one root in each component of $G$, and one receiving vertex on each triangular face. Place $\deg_G(v)-4$ units at each vertex $v$ and four more at each root. They can all be sent by edge-disjoint paths to the prescribed receivers of distinct triangles. Paths of length zero are allowed.
\end{theorem}
\begin{proof}
Replace each edge by two opposite unit-capacity arcs, supply the units by arcs from a source and add one unit arc per triangle from its receiver to a sink. For any source side with ordinary vertices $S$, there are at most $c$ roots in $S$ and at least $T$ receiving arcs out of it. Equation \eqref{cut} gives $D(S)+T\ge K(S)+4c$, so every cut has capacity at least the total supply. Use integral max-flow min-cut \cite{FF}, cancel opposite flows, discard cycles and decompose the resulting flow into paths.
\end{proof}
In particular, among units starting at a prescribed set of vertices, at most the area of the union of disks of radius $j+1$ about them divided by $\U$ can arrive in $j$ steps or fewer. Their distinct receiving triangles lie in this union. This interpretation concerns paths of a combinatorial flow. Individual angles need not be preserved along the paths.

\section{Filled neighbourhoods}\label{layers}
Choose one or two centres and discard original components without centres. Let $A_j$ be the induced subgraph on vertices at graph distance at most $j$ from the nearest centre. Form $S_j$ by adding to its vertex set all vertices of $G$ in bounded faces of the whole drawing of $A_j$. Use subscripts $j$ for the quantities of \eqref{cut}. These sets are nested because the unbounded complementary regions decrease. Every added vertex can reach $A_j$ within $S_j$ by following a path to a centre until first meeting $A_j$. Edges from added vertices cannot leave the filled region except by ending on its boundary. Edges between original vertices of $A_j$ were already present. Thus every cut edge starts on $A_j$, on the outer walk of its filled component, and ends in $A_{j+1}$. The cuts are pairwise edge-disjoint.

\begin{lemma}
For $j\ge1$, if $K_\partial$ denotes the excess at the vertices in $S_j$ incident with cut edges and $I$ is the set of centres, then
\[
 D_j\le2b_j+K_\partial,\qquad
 D_j\ge2K(S_j)-K_\partial+8c_j-2T_j+2H_j
 \ge 2K(I)+8-2T_j .
\]
\end{lemma}
\begin{proof}
At an outer vertex of induced degree $d$ visited $s$ times by the outer walk, allow $2s$ units to cover $4-d$ when it sends cut edges and zero otherwise. Only leaves have a deficit, of one. Charge each to its neighbour. A vertex with $l\ge1$ outer leaf neighbours has $s\ge l$ by the outgoing bridge steps. For $d\ge3$, $2s+d-4\ge l$. For $d=2$ with a leaf both edges are bridges on the outer walk and $s=2$. No component has just two vertices since it contains a centre and its neighbours. This proves the first inequality. Substitute $b_j\ge(D_j-K_\partial)/2$ into \eqref{cut}. Centres send no cut edges and all excesses are nonnegative, giving the remaining inequalities.
\end{proof}

Write $[x]_+=\max(0,x)$. A single centre of degree at least $k$ gives
\[
 m\ge k+2\sum_{j\ge1}\pos{k-\floor{\pi j^2/\U}} .
\]
Indeed its filled neighbourhood lies in the radius-$j$ disk. For two centres of degree at least $k$ at Euclidean distance $a$, put
\[
 W_j(a)=\min\{2\pi(j+1/2)^2,\ \pi j^2+2aj\}.
\]
The radius-$j$ disks have convex hull of area $\pi j^2+2aj$. Also every point of an edge of $A_j$ is within $1/2$ of an endpoint. The union of the enlarged disks has connected complement, so contains the filled regions as well. Thus $T_j\U\le W_j(a)$, and
\begin{equation}\label{finite}
 m\ge 2k-2+2\sum_{j\ge1}\pos{2k-4-\floor{W_j(a)/\U}} .
\end{equation}
The first term counts the cut at $j=0$ and improves to $2k$ for nonadjacent centres. Each positive summand guarantees a vertex at distance at least $j+1$ from the centre set.

\begin{proof}[Proof of Theorem~\ref{asymp}]
Set $A=2k-4$, $C=8\pi/\sqrt3$. Bound the sum in \eqref{finite} below by the midpoint sum of $[A-Cx^2]_+$ on unit intervals, omitting $[0,1]$. The integral over the positive half-line is $2A^{3/2}/(3\sqrt C)$. The midpoint error is bounded per complete quadratic interval and is $O(\sqrt A)$ on the last partial interval by the derivative bound. Subtracting $[A-C/4]_+$, doubling and adding $2k-2$ gives the claim. For $a=o(\sqrt k)$ use the second area bound on $j=O(\sqrt k)$. The total additional loss from $2aj/\U$ is $O(ak)=o(k^{3/2})$, and halving $C$ multiplies the leading coefficient by $\sqrt2$. For odd $k$ each component containing a degree-$k$ vertex has at least two by parity.
\end{proof}

\section{Counting small sectors}\label{initial}
\subsection{A component and its convex hull}
Work henceforth in a single component containing a vertex of degree eleven. Call vertices of degree eleven high and those of degree four low. Write $n,m,t,b$ for the order, size, number of high vertices and outer length. Here $t$ is positive and even. Let $f_k$ count bounded faces of length $k$. A \emph{long face} is a bounded face of length at least five. Put
\[
 F=\sum_{k\ge4}(k-3)f_k,\quad H=\sum_{k\ge5}(k-4)f_k,\quad L=\sum_{k\ge5} f_k.
\]
Counting degrees, faces and edge sides yields
\[
 m=2n+7t/2,\quad n=b+F+3+7t/2,\quad
 f_3=b+4+7t+H,\quad f_4=F-H-L.
\]
Walks of lengths at most five are simple when facial, since a repetition splits off a closed walk of length at most two, impossible without loops or immediate reversals. A quadrilateral is a nondegenerate rhombus by intersecting two unit circles.

Measure angles in units of $60\degc$, except in trigonometric expressions explicitly given in radians. Sectors are counted at each visit of a face. A bounded $k$-face has angle sum $3(k-2)$ even with repetitions. Indeed follow the boundary with the face on the left, separating visits within small disjoint vertex disks and offsetting along edge sides into the face. For sufficiently small offsets this gives a simple inner contour, since the connected graph has one boundary walk per face. Each rounded corner contributes signed turn tending to $3$ minus its sector angle, and the edge portions have turn zero. The same procedure on the outer walk, with the graph on the left, gives total turn six. In particular a bounded $k$-face has at most $k-3$ angles at least three.

Let $r(v)$ count triangular sectors, $\beta$ the number of distinct outer low vertices, and put
\[
 \delta=\sum_{\rm high}(5-r(v)),\qquad
 B=\delta+\sum_{\rm outer\ low}(3-r(v)).
\]
All summands are nonnegative. At a strict hull vertex, the wedge containing the edges has angle less than three and contains at least $r(v)$ triangular sectors. The hull turn is at most $3-r(v)$, strictly less if $r(v)\le2$ since degree at least four requires another positive sector. Necessarily $r(v)\le2$ there. Thus $B\ge7$, and the number of hull vertices is at most $B$, or $B-\delta$ if $\delta\le2$. The outer walk has length at least the convex perimeter, by shortcutting between extreme points and uncrossing if needed. We use the classical polygonal isoperimetric bound for perimeter at most $p$ and at most $h$ vertices,
\begin{equation}\label{poly}
 \mathcal P(p,h)=\frac{p^2}{4h}\cot(\pi/h).
\end{equation}
For a short proof, maximize area over convex polygons of perimeter at most $p$ with at most $h$ vertices. After fixing a vertex the family is compact if repetitions and flat corners are allowed. Suppress these in a maximizer. Its perimeter is $p$ by scaling. Sliding any vertex on the ellipse with foci its neighbours and fixed sum of adjacent lengths shows the lengths are equal. Otherwise the height over the chord can be increased locally while retaining strict convexity, since the unique highest point on that half ellipse is on the perpendicular bisector. For an equilateral $q$-gon, write the complex vertices as $z_j=\sum_{\nu=0}^{q-1}c_\nu e^{2\pi i\nu j/q}$. By orthogonality the signed area and sum of squared edge lengths are respectively
\[
 \frac q2\sum_\nu|c_\nu|^2\sin(2\pi\nu/q),\qquad
 4q\sum_\nu|c_\nu|^2\sin^2(\pi\nu/q)=p^2/q .
\]
The ratio on each nonconstant mode is at most $\cot(\pi/q)/4$. Now $\cot(\pi/q)/q$ increases with $q\ge3$ by differentiation, giving \eqref{poly}. For integer perimeter budgets we may also cap $h$ at the number of steps when the hull comes from a walk of unit steps. We use zero if fewer than three vertices are allowed. Since $\cot x<1/x$ for $0<x<\pi/2$, this gives the ordinary bound $p^2/(4\pi)$ for simple polygons by passing to the convex hull. It applies also to the signed area of a polygonal walk, by splitting at crossings into simple loops, with coincident segments handled by perturbation and continuity.

An interior low vertex has $r\le2$ unless it has three triangles and one straight sector of a long face. Let $X$ count these exceptions. Then $X\le H+L$ and
\[
 3f_3\le 2(n-t)+\beta+5t-B+X,\quad
 2F\ge6+11t+3H+B+(b-\beta)-X\ge13+11t .
\]
For $t\ge4$ this gives $F\ge29$, $n\ge b+46$. If $m\le114$ then $n\le50$, $b\le4$, and area at most one cannot contain $b+4+7t$ triangles. Thus we need only $t=2$, giving
\begin{equation}\label{two}
 m=2n+7,\quad n=b+F+10,\quad f_3=b+18+H,\quad
 X\ge28+3H+B+b-\beta-2F .
\end{equation}

\subsection{Pairing opposite angles}
An angle is \emph{small} if it is less than one. A rhombus is \emph{thin} if it has small angles and \emph{fat} otherwise. Let $A,A_4$ count small thin-rhombus sectors at high and low vertices, respectively. Let $J,Z$ count rhombi with both small angles high, respectively both low. Since the two high vertices have at most two common unit neighbours, $J\in\{0,1\}$. Pairing opposite angles gives
\begin{equation}\label{pair}
 A_4=A-2J+2Z,\qquad \fat=f_4-A+J-Z .
\end{equation}
At high vertices let $o$ count exterior sectors, $w$ the small ones among them, and $u$ the small long-face sectors. Each high vertex has at least six small sectors by positivity and the angle sum. If together they have $12+\eps$ small sectors, then
\[
 0\le\eps\le\delta,\quad o-w\le\delta-\eps,\quad A=12+\eps-u-w.
\]

At a low vertex let $a(v)$ count small thin-rhombus sectors. At an interior low vertex let $c(v)$ count long-face sectors of angle at least three. Then
\[
 a(v)\le 2-r(v)+c(v)\quad\text{in the interior},\qquad
 a(v)\le 3-r(v)\quad\text{on the exterior}.
\]
Indeed three triangular or small rhombus sectors force the remaining angle to be at least three, and four such sectors cannot fill the circle. Sum the slacks on the right minus the left to obtain $\eta\ge0$. Write $C=\sum_{\rm interior\ low} c(v)$ and $E_0=b-\beta-o$. Summing $r(v)$ yields
\[
 A_4=2F-28-(b-\beta)-3H-\delta+C-\eta .
\]

\begin{lemma}\label{capacity}
On a long face of length $k$, let $S_f$ count small sectors and $C_f$ its contribution to $C$. Then $S_f+C_f\le3(k-4)$. A pentagon with two angles at least three has these angles nonconsecutive, and only their common neighbour can be small.
\end{lemma}
\begin{proof}
At the ends of any edge, adjacent face angles $\theta,\psi$ on the same side satisfy
\begin{equation}\label{adj}
 \theta<1\quad\Longrightarrow\quad \psi>(3-\theta)/2.
\end{equation}
Otherwise the rays from the endpoints meet on that side at distances $\sin\psi/\sin(\theta+\psi)$ and $\sin\theta/\sin(\theta+\psi)$, where here the sine takes angle units. The first is at most one and the second strictly less than one. This violates the drawing conditions. In particular small sectors are not consecutive. For $k\ge6$ use $\floor{k/2}+k-3\le3(k-4)$.

A pentagon with two angles at least three has triangular hull $ABC$. If the order is $A,P,Q,B,C$, put $d=AB$. Here $AC=BC=1$ and $1<d<2$, since for $d\le1$ no nonextreme point of the hull can be at distance one from $A$. On $AB$ mark $D,T$ with $AD=BT=1$. Points $P,Q$ lie on the arcs $DC,TC$ centred at $A,B$ respectively. For fixed $Q$ the maximum distance to the first arc occurs at an endpoint by the cosine law, since the rays lie within the hull angle at $A$. Apply the same argument at $B$. This gives $PQ\le\max(2-d,\sqrt{2-d})<1$.

In the other order $A,P,B,Q,C$, the rays at $B$ occur as $BA,BP,BQ,BC$ within the hull angle, allowing coincidence at the extremes. This follows from simplicity and orientation at the hull vertex. As $BP=BQ=1$, the cosine law gives $CP>CQ=1$ and $AQ>AP=1$. The angles at $A,C$ therefore exceed one. This leaves at most one small angle, proving the lemma.
\end{proof}

Put $\kappa=3H-C-u$. By Lemma~\ref{capacity} it bounds the number of small long-face sectors at low vertices from above. Since $C\le H+L$, we have $\kappa\ge K=\max(0,2H-L-u)$. Substitution in \eqref{pair} gives the exact identities
\begin{align}
 D:=2F-40+2J&=\delta+\eps+(o-w)+E_0+2Z+\kappa+\eta,\label{slack}\\
 R:=D-\delta-\eps-(o-w)-2Z-K&=E_0+(\kappa-K)+\eta\ge0.\nonumber
\end{align}
In particular $F\ge19$ and $n\ge32$. The term $E_0$ keeps track of repeated exterior visits before simplicity has been proved.

\section{Area tests and the exterior walk}\label{areas}
\subsection{A lower bound on occupied area}
Call an interior low vertex good if it meets no long face and has $r\ge1$. There are at most $4L+H-u$ interior low vertices on long faces. If $g$ are good, counting triangular sectors gives
\[
 3f_3\le 3\beta+10-B+2(4L+H-u)+X+2g,\quad
 g\ge g_0=\max\left(0,\ceil{\frac{44+B-9L+3o+2u}{2}}\right),
\]
using $X\le H+L$ and $\beta\le b-o$. At a good vertex there are two rhombus angles summing to four or three summing to five. Their sines sum to at least $\sqrt3/2$ by concavity on $[0,3]$ in angle units. Indeed at fixed sum a minimum occurs with all but one entry at endpoints, by varying pairs. Each rhombus is counted at most four times and each fat rhombus has area at least $2\U$.

A high vertex with five triangles, no exterior sector and no small long-face sector has six small thin-rhombus angles summing to one. Their sines sum to at least $2\U$ by the same argument. There are at least $2-\delta-o-u$ such vertices, with at most $J$ shared rhombi, each of area less than $2\U$. Hence a lower bound on total bounded area is
\begin{equation}\label{low}
 \low=\U\left[b+18+H+
 \max\{g_0/2,\,2\fat+2\max(0,2-\delta-o-u-J)\}\right]+\mathcal L .
\end{equation}
The two estimates inside the maximum can use the same rhombi.

Here $\mathcal L$ is a lower bound on long-face area computed as follows. Require capacity at least $X_*=\max(0,28+3H+B+o-2F)$ by \eqref{two}. For a face of length $4+i$, allow capacity $i$ or $i+1$ for vertices counted in $X$. At capacity $i$ charge $\U$ if $i=1$ and zero otherwise, using the simple unit pentagon bound of B\"or\"oczky, Kert\'esz and Makai \cite[Theorem 1]{BKM}. At full capacity $i+1$, suppressing the straight angles leaves a closed three-step walk of positive area, hence a triangle of positive integer side lengths summing to $4+i$. Charge the minimum Heron area of such triangles. Minimize the sum over $L$ positive integers $i$ summing to $H$ and the two capacities per term, with total capacity at least $X_*$. An empty feasible set rejects the parameters. Each actual face can use the first choice unless it has $i+1$ such straight vertices, so the minimum is safe even though capacities may overestimate the counts.

\subsection{Perimeter savings}
The hull has at most
\[
 h_* = C_0+\min(o,\floor{\delta/3}),\qquad C_0=B-\delta
\]
vertices because every high hull vertex consumes at least three units of $\delta$. Replace the two steps at each small high exterior sector by a chord of length less than one. These pairs do not share steps by \eqref{adj}. All hull vertices are still visited, since a hull vertex has an exterior sector greater than three. Thus
\begin{equation}\label{outer}
 \low\le\mathcal P(b-w,\min(h_*,b-w)).
\end{equation}
If $J=1$, $Z=\eta=0$, every low hull vertex has a small thin-rhombus angle opposite a high vertex by equality in the exterior slack. All hull vertices are then within distance two of a high vertex. The convex hull of the two radius-two disks has area less than $8+4\pi$ since the two centres are less than two apart. The check uses this when $J=1$ and $R+2Z=0$.

If the outer walk repeats a vertex, draw a simple loop through it joining two exterior sectors in the unbounded face, otherwise disjoint from the graph. Both sides contain edges. This separates two connected subgraphs sharing just the vertex, with outer lengths $b_1+b_2=b$ and the bounded faces partitioned between them. Each side contains a cycle since only the common vertex may have degree below four. Thus $b_i\ge3$, and $4n_i-2m_i\le3$ gives at least $b_i+1$ triangles by \eqref{cut} applied as Euler's identity to that side. For $3\le j\le6$, $(j+1)\U>\mathcal P(j,j)$, so $b_i\ge7$. The function $\mathcal P(x,x)$ is convex for $x\ge2$, with second derivative $(\pi/x)^2\csc^2(\pi/x)\cot(\pi/x)/(2x)$. A repetition therefore requires
\begin{equation}\label{repeat}
 b\ge14,\qquad \low\le\mathcal P(7,7)+\mathcal P(b-7,b-7).
\end{equation}
The check in Section~\ref{check} excludes this for every remaining parameter set before using simplicity. From here on the outer walk is a simple polygon, $o\le2$ and $E_0=0$.

\subsection{Two ends of a thin rhombus}
Traverse the outer polygon counterclockwise. A low outer vertex has three bounded sectors, two side sectors and one middle sector. Call it regular here if its two side sectors are triangles and the middle one is a small thin-rhombus angle. Let $z$ count such vertices opposite low vertices in their rhombi. Certainly $z\le2Z$. We give a test for $z\le Z$.

Suppose both small corners of one rhombus are regular. Write $\alpha$ for the small angle in radians. Along the long diagonal of length $d=2\cos(\alpha/2)$, the two outer steps from either end make angles $\pm\theta$ with the ray towards the other end, where $\theta=\pi/3+\alpha/2$. Consistent orientation pairs the neighbours on each side of this line by an outer arc. Their separation is
\[
 c=d-2\cos\theta=2\sin(\pi/6+\alpha/2)\in(1,\sqrt3).
\]
The ends have no common outer neighbour along the polygon, since both common unit neighbours already use interior edges at these ends. The two arcs have lengths at least two and sum $b-4$. Close each by a chord. The intervening hexagon has area $(d+c)\sin\theta\le2+\sqrt3$ by the two trapezoids. Add the signed areas of the two closed arcs, maximizing the sum of squared perimeters at the endpoints of the allowed range. This gives
\begin{equation}\label{double}
 \low\le 2+\sqrt3+\frac{(2+\sqrt3)^2+(b-6+\sqrt3)^2}{4\pi}.
\end{equation}
Set $z_0=Z$ if this fails, and $z_0=2Z$ otherwise. Then $z\le z_0$ without any convexity assumption on the outer polygon.

\section{Tracing a turn through a triangle}\label{angles}
\subsection{Accounting on the boundary}
The $C_0$ nontriangular bounded sectors at outer low vertices can occur beside boundary edges or in the middle. We use the following counts.
\begin{itemize}
\item $E$ counts low--low boundary edges incident on the inside with a nontriangle. Of these $\ell$ meet long faces and $f$ meet fat rhombi.
\item $a$ counts high--low boundary edges incident on the inside with a nontriangle. Of these $a_0$ have a small thin-rhombus angle at the low end.
\item $M$ counts small thin-rhombus middle sectors at low vertices. The remaining nontriangular middle sectors number $m_0$, including $j$ small long-face sectors.
\end{itemize}
Let $\eta_b$ be the boundary contribution to $\eta$. A low--low boundary edge on a thin rhombus uses one unit of slack at its obtuse end, one on a fat rhombus or long face uses two. Thus
\begin{align}
 \eta_b&=E+\ell+f+a-a_0+m_0,\qquad M=C_0-2E-a-m_0,\label{boundary}\\
 0&\le\eta_b\le R,\qquad \kappa\le U:=K+R-\eta_b.\nonumber
\end{align}
High--high boundary edges make no contribution here.

At a high vertex with $6+\eps_i$ small sectors the other $5-\eps_i$ sectors have total excess above one strictly less than $1+\eps_i$. Hence at most $\eps_i$ sectors have angle at least two. Each edge counted by $a_0$ uses a distinct angle greater than two at a high vertex, since two boundary edges flanking the same inside sector would leave no room for the other incident edges there. Consequently $a_0\le\min(2o,\delta-\eps,\eps)$.

If $\tau$ denotes the total turn at high vertices, then
\[
 \tau\le-2o+h,\qquad
 h=\begin{cases}0&o=w,\\
 \min(\delta,o-w+\eps-a_0)&o>w.
 \end{cases}
\]
Indeed the turn is exterior angle minus three. An exterior angle at a high vertex is at most $6-r(v)$, giving the $\delta$ bound after summing. A nonsmall exterior angle is strictly less than $2+\eps_i$ minus the local contribution to $a_0$, by reserving the other nonsmall angles and their required excess. At a small exterior angle that local contribution is at most $\eps_i$.

If $o=1,w=0,\eps=a_0$, the exterior angle there is in $[1,2)$. Shortcut its two edges by a chord. This adds signed area at least $\U$, preserves the hull and gives perimeter at most $p'=b-2+\sqrt3$. For a simple resulting polygon use the hull bound with $h'=\min(b-1,h_*)$. Otherwise split at a point where the interior of the chord meets the remaining arc. Both loops can be taken to have length at least one. An intersection beyond the first and last edges leaves a full edge on each loop. An intersection with an end edge other than at the common endpoint requires collinear overlap, in which case split at the midpoint of that edge, since the chord has length at least one. This also covers an end edge lying on the chord. Thus
\begin{equation}\label{shortcut}
 \low\le\max\left\{\mathcal P(p',h'),\frac{(p'-1)^2+1}{4\pi}\right\}-\U .
\end{equation}

Let $\Lambda$ be the sum of the angles of all nontriangular middle sectors at outer low vertices. Let $s$ count small angles at the ends of the $\ell$ low--low long-face edges. Then $j+s\le\kappa$ and $s\le\ell$. A low vertex contributes the sum of one minus each of its three inner angles. A low--low rhombus edge thus contributes $-1$ from its ends. A low--low long-face edge contributes strictly less than $1/2$ by \eqref{adj} if either angle is small, and at most zero otherwise. A high--low edge contributes at most one at its low end, strictly less for nontriangles. Summing turns gives
\begin{align}
 \Lambda&\le D_0:=C_0-3E+3\ell/2-2o+h-6,\qquad D_0>0,\label{turn}\\
 6&<M+j+a-E+\ell+s/2-2o+h .\label{turn2}
\end{align}
For the first bound retain the exact middle contribution $M+m_0-\Lambda$ and use $\ell/2$ for long edges. For the second retain only positive middle contributions, each less than one. If $\Lambda=0$ or if there are no positive middle contributions, a positive total turn must use a strict estimate on a long edge, at a high--low edge or at a high vertex (the high turn bound is strict when $o>0$ by the remaining positive small angles). This explains both strict signs. Each low hull vertex has a small bounded angle. Counting possible sites also gives the hull vertex bound
\begin{equation}\label{corners}
 \min(C_0,M+j+E-\ell-f+s+a)+\min(o,\floor{\delta/3}).
\end{equation}

\subsection{The cancellation}
Start at an outer low vertex $P$ with a small middle rhombus angle $\alpha$ opposite a high vertex $A$. Make one \emph{trace} for each triangular side sector there. Write $PNT$ for this triangle, with $N$ the boundary neighbour, so the rhombus uses $PT$ and $TA$. Let $Y$ be the number of traces. At least $p_0=\max(0,M-2E-a-z_0)$ regular vertices have a high opposite corner. Also at most $2E+a$ of the $2M$ side positions are nontriangular. At most $2Z$ middle sectors opposite low vertices can each lose one trace from this count, with at most $z_0$ losing a second. Thus
\begin{equation}\label{Y}
 Y\ge Y_0=\max(2p_0,2M-2E-a-2Z-z_0).
\end{equation}

Call the two high vertices separated if $J=1$ or their distance exceeds two. Either condition rules out adjacency, since a thin rhombus has long diagonal greater than $\sqrt3$. Set $\iota=0$ in the separated case and $\iota=\min(2,\eps-a_0)$ otherwise.

\begin{lemma}\label{trace}
The two ends of a trace satisfy the aggregate bound
\begin{equation}\label{traceineq}
 Y<2(2+\delta+o)+\iota+2\Lambda .
\end{equation}
\end{lemma}
\begin{proof}
At most $2o$ traces have $N$ high. If $T$ is high, $AT$ is a high--high edge, with at most one such trace per side since the obtuse end of the rhombus along that edge is unique. The angle $3-\alpha$ at $T$ exceeds two and is distinct from the angles charged to $a_0$. Of its two incident edges one leads to a high vertex, the other to $P$ with a triangle on the other side. Hence this second exception occurs at most $\iota$ times.

For all other traces, shown schematically in Figure~\ref{fig:trace}, let $\mu$ be the middle sector at $N$ next to the triangle, and $\lambda$ the sector at $A$ across $AT$ from the rhombus. Denote their corresponding sectors at $T$ along $NT,AT$ by $\gamma,\zeta$. The four sectors at $T$ give
\begin{equation}\label{local}
 1+(3-\alpha)+\gamma+\zeta=6,\qquad \gamma+\zeta=2+\alpha .
\end{equation}
This is an identity of occurrences even if a face is repeated.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=2.05,line join=round,line cap=round]
\coordinate (P) at (0,0);
\coordinate (N) at (-1,0);
\coordinate (T) at (-.5,.8660254);
\coordinate (A) at (-.5,1.8660254);
\coordinate (Q) at (0,1);
\fill[teal!13] (T)--(A)--(Q)--(P)--cycle;
\fill[orange!14] (P)--(N)--(T)--cycle;
\draw[thick] (P)--(T)--(A)--(Q)--(P) (N)--(T);
\draw[line width=1.2pt] (-1.7,-.13)--(N)--(P)--(.65,-.2);
\draw[thick] (N)--++(147:.67) (T)--++(165:.7) (A)--++(192:.72);
\foreach \v/\x in {P/below,N/below,T/right,A/above}
  \fill (\v) circle (.022) node[\x] {$\v$};
\fill (Q) circle (.022);
%\draw[teal] (0,.36) arc (90:120:.36);
\node at (-.10,.43) {\small $\alpha$};
\node at (-.277,1.005) {\scriptsize $3-\alpha$};
\node at (-.395,1.485) {\small $\alpha$};
\node at (-1.08,.29) {$\mu$};
\node at (-.77,1.57) {$\lambda$};
\node at (-.8,.75) {$\gamma$};
\node at (-.73,1.14) {$\zeta$};
\node at (-.5,.56) {$1$};
\end{tikzpicture}
\caption{One trace across $PNT$. The heavy line is the exterior walk. Unfinished rays indicate local sector order only. The two shaded faces transmit $\alpha$ to $A$ and force \eqref{local} at $T$.}
\label{fig:trace}
\end{figure}

Charge $c(\theta)=0$ for a triangular sector and its actual angle otherwise. At $A$ use $c'$, which also charges zero for a small thin-rhombus angle. We claim
\[
 2\alpha+c(\mu)+c'(\lambda)>1 .
\]
A nonsmall nontriangle at either site suffices. If $\mu$ is a small thin-rhombus sector then $\gamma=3-\mu$ forces $\alpha+\mu>1$. If $\lambda$ is such a sector then $\gamma=\alpha+\lambda-1<1$, forcing $\mu$ to be neither small nor a triangular sector by \eqref{adj}. In the remaining cases both sectors are triangles or other small angles. Two triangles contradict \eqref{local}. With one small angle $\theta$, \eqref{adj} gives $2\alpha+\theta>1$. With two it gives $2\alpha+\mu+\lambda>2$.

When $\mu$ itself is a small middle rhombus sector opposite a high vertex, the reverse trace from $N$ across the same triangle is also nonexceptional. Pair the traces, using $2\alpha+2\mu>2$ with no extra charges. Thus no starting angle is charged again as a neighbour. Let $A_0$ be the sum of all small middle angles opposite high vertices, counted once even if they start no traces. Each remaining middle angle is used as a neighbour at most twice, and each sector at a high vertex at most once per incident side. High nontriangular angles sum to $2+\delta$, and the copies of the angles in $A_0$ are free under $c'$. The total available for nonexceptional traces is at most
\[
 4A_0+2(\Lambda-A_0)+2(2+\delta-A_0)=2\Lambda+2(2+\delta).
\]
The inequalities are strict if any such trace exists, and the right side is positive otherwise. Adding the exceptions proves \eqref{traceineq}.
\end{proof}

\begin{corollary}\label{arbitrary}
For a connected matchstick graph with simple outer walk, $t\ge1$ high vertices of arbitrary degrees at least seven and all remaining vertices of degree four, write $e_H$ for the number of high--high edges. With the same sector counts and actual high turn $\tau$,
\[
 6<t+\delta+o+e_H+\tau+2Z+m_0+3(a+\ell)/2 .
\]
\end{corollary}
\begin{proof}
The high nontriangular angles now sum to $t+\delta$. Allow $2e_H$ third-vertex exceptions in Lemma~\ref{trace}. Use $Y\ge2M-2E-a-4Z$ and the actual-turn version $\Lambda\le M+m_0+a-E+3\ell/2+\tau-6$ of \eqref{turn}. Cancellation gives the claim.
\end{proof}
For example, if two nonadjacent interior high vertices each have five triangular sectors and all boundary edges meet triangles, then $2Z+m_0\ge5$ regardless of the boundary length.

\section{Where a trace can end}\label{sites}
\subsection{Positions on long faces}
Discard the exceptional traces of Lemma~\ref{trace}, those with $\lambda$ a nonsmall nontriangle or small exterior angle, and those with $\mu$ counted in $m_0$. Each discarded sector at $A$ or $N$ can affect at most two traces. The number left is at least
\[
 W=Y_0-2(w+\delta-\eps+m_0+o)-\iota .
\]
If we keep the $j$ small long-face sectors among the $m_0$ as possible neighbours, there are at least $P_0=W+2j$ traces in the larger collection. These are lower bounds and can be negative.

In this larger collection each of $\mu,\lambda$ is triangular, a small thin-rhombus sector or a small long-face sector. A small thin-rhombus angle would force the corresponding angle at $T$ above two and hence the other angle below one by \eqref{local}, impossible by \eqref{adj} and the list of possibilities. Two triangles are impossible as well. Thus at least one small long-face angle occurs, necessarily at $\lambda$ in the smaller collection. The corresponding angle at $T$ is strictly between one and two by \eqref{adj} and \eqref{local}, since the other angle is at least one.

All four sectors at $T$ are bounded. Its unique angle greater than two identifies the thin rhombus and its high and low neighbours $A,P$. The triangle across $PT$ is then fixed. Distinct retained traces therefore have distinct interior low vertices $T$. Each uses a long-face position outside those counted by $C,u$. The $j$ middle sectors and the $2\ell$ ends of boundary edges occupy further distinct positions. Since $C+u\ge3H-U$, we get
\begin{equation}\label{slots}
 P_0\le S_0:=4L-2H+U-j-2\ell .
\end{equation}

At least $V=\max(0,2L-H)$ long faces are pentagons. Choose $V$ of them. At least
\[
 V_2=\max(0,3H-u-U-(H+L-V))
\]
of these have two interior low angles at least three, since $C\ge3H-u-U$ and the total capacity for $C$ is $H+L$, reduced by one for each chosen pentagon lacking two such angles. Require $V_2\le V$. By Lemma~\ref{capacity} any small sector on one of these $V_2$ faces lies between the two angles at least three, so cannot be used by a retained trace.

In the separated case a pentagon contains at most one high vertex. For distance greater than two this follows by the shorter arc. For $J=1$ both common neighbours already belong to the shared thin rhombus. At each such neighbour the two edges to high vertices are consecutive only on the rhombus side, since its degree is four. No other face can use that two-edge path. A bounded hexagonal face is simple, since a repetition would split it into two three-cycles. Both bound triangles on the opposite side from the hexagonal face and so have negative signed area when traversed with the hexagonal face on the left, impossible. Thus at most two of its corners are high. For $k\ge7$ at most $\floor{k/2}\le k-4$ sectors are small. In particular separation implies $u\le H$.

\begin{lemma}\label{oneside}
A small angle of a unit pentagon cannot have both neighbours strictly between one and two.
\end{lemma}
\begin{proof}
Take counterclockwise order $B,T_1,P,Q,T_2$ with angle $\lambda<1$ at $B$ and angles $\theta_i\in(1,2)$ at $T_i$. Put $\varphi_i=(3-\theta_i)/2$, using angle units also for cosines below. From $BT_1$ the directions of $BP,BQ$ are $\varphi_1,\lambda-\varphi_2$ by the two isosceles triangles. The first exceeds the second by an amount in $(0,3)$, so $BPQ$ is clockwise. With $r=BP=2\cos\varphi_1>1$, $s=BQ=2\cos\varphi_2>1$,
\[
 \cos\angle BPQ=(r^2+1-s^2)/(2r)<r/2=\cos\varphi_1.
\]
Thus $\angle BPQ>\varphi_1$, and $\angle BQP>\varphi_2$ similarly. At $P$ the counterclockwise turn from $PB$ to $PT_1$ is $\varphi_1$, and that to $PQ$ is larger and less than three. The polygon therefore turns right at $P$, and by reflection also at $Q$. This contradicts Lemma~\ref{capacity}.
\end{proof}

When $g=H-L\le1$ the long faces are exactly $V$ pentagons and $g$ hexagons. Let $\rho=1$ under separation and $2$ otherwise. Assign each retained trace to one supporting small sector. By Lemma~\ref{oneside} and uniqueness of $T$, each pentagonal sector is used at most once. A hexagonal small sector is used at most twice, and the hexagon has at most two high corners. We obtain
\begin{align}
 P_0&\le 2(V-V_2)+g\min(6,2(u+j)),& P_0&\le u+j+3g,\label{pent}\\
 W&\le\min(u,\rho(V-V_2))+g\min(4,2u),& W&\le u+2g.\nonumber
\end{align}
The second column allows one extra use of each supporting sector on a hexagon. If $J=g=1$, $V_2=V$, $W\ge4$ and $m_0=0$, at least four distinct interior low vertices and two supporting high vertices exhaust the hexagon. Thus $s=0$, since on each pentagon any small angle is flanked by interior vertices. We reapply \eqref{turn2} with this value.

\subsection{A restriction using a fat rhombus}
Assume $H=0$, $J=1$, $o=\eps=0$. Here $j=\ell=0$, and \eqref{boundary} gives $U=R-\eta_b\ge0$, a possibly loose bound for $\kappa=0$. Put $N_0=Y_0-2\delta-S_0$. We show
\begin{equation}\label{fat}
 N_0\le m_0,\qquad
 N_0>0,\ M\ge2\ \Longrightarrow\ D_0>m_0+1.
\end{equation}
There are no exceptional traces. Discard at most $2\delta$ traces with $\lambda$ a nonsmall nontriangle, retaining every kind of $\mu$. At each high vertex the sum of the six small angles is at most one. Thus $\lambda$ cannot be a small thin-rhombus angle, which would give $\alpha+\lambda>1$ by \eqref{local}. The only other bounded faces are rhombi and $o=0$. Thus it must be triangular, so $\gamma=1+\alpha$, and $\mu=2-\alpha$ is a fat rhombus angle.

The same $\mu$ cannot be used from both sides. Otherwise its opposite corner $D'$ in the fat rhombus has two flanking triangles coming from the two sectors $\lambda$. These connect $D'$ to two high vertices. If the vertices coincide, the three sectors occupy three consecutive pairs of rays forming a full cycle at $D'$, contradicting minimum degree four. If distinct, $D'$ is one of their two common neighbours in the shared thin rhombus. Its remaining sector is that rhombus angle, of size $4-\mu=2+\alpha$, so the shared small angle is $1-\alpha$. This and $\alpha$ use the entire small-angle allowance at the corresponding high vertex, which has further positive small angles. This proves $Y_0-2\delta\le m_0$, hence the first assertion. If $N_0>0$, one pair $\alpha,\mu$ contributes two to $\Lambda$, the other $m_0-1$ nonsmall middle sectors contribute at least one each, and if $M\ge2$ another positive angle remains. Use \eqref{turn}.

\section{Six directions and straight boundary vertices}\label{flat}
The finite check through Section~\ref{sites} leaves only $H=0$ and $n\in\{52,53\}$ within the ranges tested. The following arguments apply to these remaining cases. In particular they are not used to rule out long faces at either order.

\subsection{Simultaneous rounding}
For an oriented edge of direction $\theta$ modulo six replace its direction by $\floor{\theta+s}$ modulo six, with the same $s\in[0,1)$ for the whole graph and length unchanged. Reversed edges remain opposite. Oriented triangles remain positive equilateral triangles, and opposite edges of a rhombus still cancel. Every bounded face therefore closes. Summing bounded face boundaries inside a simple cycle shows that each cycle closes, and splitting walks at repeated vertices gives path independence. Integrating the new edge vectors puts all vertices in one triangular lattice, possibly with coincidences.

For any sector, lifting the two directions before taking the rounded difference gives its floor or ceiling, both attainable for a noninteger angle. Fat rhombi have signed area $2\U$, and thin ones zero or $2\U$. For any one specified thin rhombus a choice of $s$ gives the positive value. Internal edge cancellation in the signed area sum gives the rounded exterior walk area
\[
 \U(V_0+2r_s),\qquad V_0=b+18+2\fat,
\]
where $r_s$ counts the noncollapsed thin rhombi.

A closed unit triangular-lattice walk of length $q$ has signed area at most $\U q^2/6$. Split at repeated vertices. Lattice unit edges have no proper crossings, so it suffices to check a simple cycle, since backtracks have area zero and the piece lengths satisfy $\sum q_i^2\le q^2$. In a unit basis at angle one, let $a,d,e$ be the ranges of $x,y,x+y$. Each step changes two of these by one, so $a+d+e\le q$. In the coordinate rectangle $[0,a]\times[0,d]$, the strip for $x+y$ cuts off two corners with leg lengths summing to $a+d-e$, each at most $\min(a,d)$ because the set meets all four sides. Thus coordinate area is at most
\[
 ad-(a+d-e)^2/4\le(a+d+e)^2/12
\]
by completing a square. Multiply by $2\U$.

The check verifies $A>0$ here. Choose a rounding retaining one thin rhombus. If $w>0$, separately round one small exterior angle to zero and delete the resulting backtrack. If $\eps-a_0<o-w$, at least one nonsmall exterior angle is in $[1,2)$ by the count of sectors at least two. Round it to one. The exterior walk makes a right turn of two there, and replacing the two steps by one adds a positive triangle to signed area. The three necessary conditions are therefore
\begin{equation}\label{rounding}
 \begin{aligned}
 6(V_0+2)&\le b^2,\\
 w>0\quad&\Longrightarrow\quad 6V_0\le(b-2)^2,\\
 \eps-a_0<o-w\quad&\Longrightarrow\quad 6(V_0+1)\le(b-1)^2 .
 \end{aligned}
\end{equation}
The three choices of $s$ need not agree.

\subsection{Straight pairs}
For every remaining tuple the check verifies
\begin{equation}\label{chord}
 \low>\mathcal P(6,6)+\mathcal P(b-4,b-4).
\end{equation}
There is then no chord of the exterior polygon. A chord would divide it into two subgraphs with perimeters summing to $b+2$. In each, the endpoints have degree at least two and all others at least four. Euler's identity gives at least as many triangles as perimeter steps, forcing each perimeter to be at least six since $q\U>\mathcal P(q,q)$ for $3\le q\le5$. Convexity as in \eqref{repeat} contradicts \eqref{chord}.

Call an outer low vertex straight if all three bounded sectors are triangles. Its two inner edges lead to interior vertices. For an exterior edge joining two straight vertices, the third vertex of the incident triangle has three consecutive triangular sectors, including the triangles immediately to either side. It must be high since at a low vertex the fourth angle would be three, impossible for $H=0$. Each interior high vertex receives at most one such edge. Two edges sharing a straight vertex have distinct third vertices by the two distinct inner edges there. For disjoint edges the triples of triangles at a common receiver would be disjoint, since each flanking triangle has only one outer vertex, one of the two endpoints. Six triangles at a high vertex are impossible.

There are therefore at most $2-o$ straight--straight edges. At least $l_0=b-o-M-m_0-2E-a$ vertices are straight. Counting the union of their incident outer edges and then removing the $E+a$ nontriangular edges, the number of triangular boundary edges with neither endpoint straight is at most
\begin{equation}\label{space}
 S=b-2l_0+2-o-E-a\ge0 .
\end{equation}
At this point the check verifies $J=1$ for every remaining tuple.

\subsection{Charges through straight neighbours}
At least $Y_0-2S$ traces have $N$ straight. Vertex $T$ is interior by absence of chords and low since it is adjacent to $A$ and the high vertices are nonadjacent. The other face on $NT$ is triangular. Thus $\gamma=1$ and $\zeta=1+\alpha$, forcing a fat rhombus with angle $2-\alpha$ at $A$.

Each such fat angle at $A$ receives at most one trace through a straight neighbour. Let $D'$ be its opposite vertex. The triangle on the other side of $NT$ is $NTD'$ by sector order at $T$. Vertex $D'$ is interior because $ND'$ is an inner edge of the straight vertex. It is low since the two high vertices already share the thin rhombus and cannot also be opposite in a fat one. Both sides of $ND'$ meet triangles. A second trace cannot use the same side $AT$ because the thin obtuse sector and the triangle across its edge to $P$ are fixed. Along the other side $AT'$ it would give another straight neighbour $N'$ at $D'$. If $N'=N$, the two inner neighbours $T,T'$ of $N$ are a unit apart, whereas their separation across angle $2-\alpha>1$ is greater than one. Otherwise $D'$ has the fat angle, two triangles $NTD',N'T'D'$, and the fourth sector must also be triangular across $ND'$ (the two displayed triangles share only $D'$ since $T,T'$ are interior). These angles sum to less than six. Consequently
\begin{equation}\label{contacts}
 Y_0-2S\le\delta-\eps-(o-w),
\end{equation}
the number of nonsmall high nontriangular sectors excluding the exterior.

\subsection{Both high vertices receive a straight pair}
After \eqref{contacts} the check gives $o=\eps=m_0=a=0$, $E=J=1$, and decreasing $S$ by one would violate \eqref{space} or \eqref{contacts}. Thus both high vertices receive a straight pair. Three consecutive straight vertices are impossible, since the two receiving high vertices would be joined by the middle triangle at the common straight vertex.

The two pairs have four flanking positions counted with multiplicity. Every nonstraight vertex without a small thin-rhombus middle sector is an endpoint of the unique $E$ edge. These endpoints are adjacent so can block at most one position each. At least two flanking positions therefore have a small thin-rhombus middle sector.

Write $P,N,N'$ in order for such a flank and its straight pair (reversing order if needed). Let $B'$ receive $NN'$ and $T$ be the third vertex on $PN$. Then $NTB'$ is a triangle and $T$ is interior and low by adjacency to $B'$. Let $D'$ be opposite $P$ in its thin rhombus. At $T$ the remaining angle between $TB'$ and $TD'$ is $1+\alpha$. This gives a fat angle $2-\alpha$ at $B'$ opposite $D'$, which must be low since the high vertices already share a thin rhombus. This charge cannot coincide with one in \eqref{contacts}. The same opposite vertex $D'$ would then have its small thin angle, the fat angle and two triangles, summing to less than six. Charges on opposite flanks of the same pair occur at opposite ends of a run of three triangular sectors at a vertex of degree eleven and are distinct. Different pairs have different receivers. Hence
\begin{equation}\label{last}
 \max(0,Y_0-2S)+2\le\delta .
\end{equation}
The two remaining rows $(b,Y_0,S,\delta)=(19,6,2,3),(20,2,1,1)$ both violate \eqref{last}.

\section{Finite verification and conclusion}\label{check}
\subsection{Ranges and algorithm}
Run \texttt{python3 degree\_certificate.py} with Python 3.9 or later, using the standard library and keeping assertions enabled. A failed assertion is a failed verification, never a rejection of a tuple. We give the ranges and rejection rules to make the computation reproducible independently of the implementation. All loop endpoints are inclusive. A negative upper limit below the lower limit gives an empty range. The symbol $[w>0]$ is one or zero according to the indicated condition.

By \eqref{two} and \eqref{slack} the orders to exclude are $32\le n\le51$, together with $n=52,53$ only under $H=0$. First generate the initial tuples. In the pseudocode below $d,e$ stand for $\delta,\eps$.
\begin{small}
\begin{verbatim}
for n in 32..53, b in 3..n-10:
    F = n-10-b
    require F >= 19
    for H in 0..(F if n <= 51 else 0):
        for L in (0..0 if H=0 else 1..min(H,F-H)):
            for B in 7..2F-28-2H+L, J in 0..1:
                D = 2F-40+2J
                for d in 0..min(D,B), e in 0..min(d,D-d):
                    for o in 0..min(22,2F-28-2H+L-B), w in 0..o:
                        require o-w <= d-e
                        for u in 0..min(12+e-w,2H+L):
                            A = 12+e-u-w
                            require A >= 2J
                            K = max(0,2H-L-u)
                            rest = D-d-e-(o-w)-K
                            for Z in 0..floor(rest/2):
                                R = rest-2Z
                                require fat >= 0 and initial area tests
                                pass tuple to boundary tests
\end{verbatim}
\end{small}
The bounds on $B,o$ use $X\le H+L$ and $b-\beta\ge o$. The bound $u\le2H+L$ uses $\floor{(4+i)/2}\le2i+1$ on each long face. The other ranges are immediate from the nonnegative terms of \eqref{slack}, $f_4\ge0$ and \eqref{pair}.

For the initial area tests, evaluate \eqref{low} without the extra high-vertex contribution, using $2\fat$ in the maximum. Compare with \eqref{poly} at perimeter $b-[w>0]$ and corner bound $B-d$ for $d\le2$, $B$ otherwise, capped at the perimeter. Also use $8+4\pi$ when $J=1$ and $\texttt{rest}=0$. The routine \texttt{basic} first tries weaker tests with $o=u=0$, dropping the fat term and using $b,B$ as budgets. This only lowers the required capacity and the good-vertex count. The function \texttt{costs} tries each first summand $i=1,\ldots,H-L+1$ and each capacity $y=i,i+1$, recursing at $(H-i,L-1,\max(0,X_*-y))$ and adding the corresponding charge. At $L=0$ the empty choice costs zero precisely if both remaining requirements vanish.

Next use the full \eqref{low}, require \eqref{outer}, verify that \eqref{repeat} is impossible, require $o\le2$, and set $z_0$ using \eqref{double}. Each initial tuple then has the following extensions. Here \texttt{free}, \texttt{eta}, \texttt{cap}, \texttt{l}, \texttt{m} denote $a_0,\eta_b,U,\ell,m_0$.
\begin{small}
\begin{verbatim}
for separated in ({true} if J=1 else {true,false}):
    if separated: require u <= H
    for free in 0..min(2o,d-e,e):
        compute h and iota, test the single-corner shortcut if applicable
        for eta in 0..R:
            cap = K+R-eta
            require V2 <= V
            for E in 0..eta, l in 0..min(E,eta-E,4L+H):
                require D0 > 0
                for f in 0..min(E-l,eta-E-l):
                    for a in free..min(2o,eta-E-l-f+free):
                        m = eta-E-l-f-a+free
                        M = B-d-2E-a-m
                        require M >= 0
                        compute Y0
                        for j in 0..min(m,cap,4L+H):
                            s = min(l,cap-j)
                            apply the tests below
\end{verbatim}
\end{small}
These ranges solve \eqref{boundary} with nonnegative variables. Both $j$ and $\ell$ are bounded by the total long-face length $4L+H$. The value used for $s$ is an upper bound, weakening \eqref{turn2} and \eqref{corners}. The last tests in order are as follows.
\begin{enumerate}
\item Require \eqref{turn2} and the area bound with perimeter $b-w$ and corner count \eqref{corners}, capped at $b-w$.
\item Require $Y_0-2(2+\delta+o)-\iota<2D_0$ by \eqref{turn} and \eqref{traceineq}, then \eqref{slots}.
\item Apply \eqref{fat} and \eqref{pent} under their stated hypotheses, including the last $s=0$ test after \eqref{pent}.
\item Verify $n\ge52$, $H=0$, $A>0$. Require \eqref{rounding}, verify \eqref{chord}, require \eqref{space}, verify $J=1$ and require \eqref{contacts}.
\item Verify the hypotheses about the two remaining rows in Section~\ref{flat}, including failure on replacing $S$ by $S-1$. Verify that \eqref{last} fails.
\end{enumerate}
The remaining correspondence for \texttt{check} is given below.
\begin{center}
\small
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Code & \texttt{C}&\texttt{hi}&\texttt{exc}&\texttt{D2}&\texttt{Y}&\texttt{P}&\texttt{slots}&\texttt{F2}&\texttt{space}\\
Paper & $C_0$&$\min(o,\floor{\delta/3})$&$\iota$&$2D_0$&$Y_0$&$P_0$&$S_0$&$V_2$&$S$\\
\bottomrule
\end{tabular}
\end{center}
The variable \texttt{tau} in the code is the right side of \eqref{turn2} without $s/2$, distinct from the actual high turn in Corollary~\ref{arbitrary}.

\subsection{Directed rational estimates}
The certificate uses no floating-point comparisons. The code verifies $\pi_- =3.1415926<\pi<3.1415927=\pi_+$ by the identity $\pi=16\arctan(1/5)-4\arctan(1/239)$ (apply the tangent addition formula and use the first quadrant for $\pi/4$). It uses fourteen terms of the alternating series and the next term for the error. Squaring verifies $1.7320508<\sqrt3<1.7320509$. All lower charges use the lower endpoint divided by four for $\U$. Heron areas for perimeter $k$ and sides $a,b,c$ use the integer square root of $10^{16}k(k-2a)(k-2b)(k-2c)$ divided by $4\cdot10^8$.

For $\mathcal P(p,h)$ the routine \texttt{upper} uses $x=\pi_-/h$, with $h\ge3$ after capping, and replaces $\cot(\pi/h)$ by
\[
 \frac{1-x^2/2+x^4/24-x^6/720+x^8/40320}
 {x-x^3/6+x^5/120-x^7/5040}.
\]
This is an upper bound by monotonicity, alternating remainders and positivity of the denominator for $0<x<1.048$. Use $1.733$ above $\sqrt3$ in \eqref{double} and \eqref{shortcut}. In the latter, scale the perimeter-$b-1$ polygon bound by $((b-2+1.733)/(b-1))^2$ so that the integer corner cap stays valid. The initial disk-hull test uses $\pi_+$, and denominators of circular area bounds use $\pi_-$. All comparisons are between integers or fractions.

\subsection{Counts}
Each initial tuple is classified by the deepest test reached on any extension. The preliminary column combines \texttt{area}, \texttt{repeat} and \texttt{pre}. The following columns give the first test failed on a deepest branch. The last three counts at order 53 are separated below the table.
\begin{center}
\small
\begin{tabular}{rrrrrrrrr}
\toprule
$n$ & Initial & Prelim. & Angle & Sites & Fat & Pentagon & Rounding & Later\\
\midrule
32--46&0&0&0&0&0&0&0&0\\
47&9&8&1&0&0&0&0&0\\
48&198&79&119&0&0&0&0&0\\
49&1673&593&1080&0&0&0&0&0\\
50&9327&3776&5379&170&0&2&0&0\\
51&40750&19521&16780&3620&0&829&0&0\\
52&6341&2679&1089&2469&39&5&60&0\\
53&15008&7238&1240&5533&168&59&734&36\\
\bottomrule
\end{tabular}
\end{center}
Of the 36 tuples, 32 stop at \eqref{space}, two at \eqref{contacts} and two at \eqref{last}. None survives. This proves the component bounds by \eqref{two}. Below 115 edges a component containing high vertices leaves at most three edges for any others, impossible at minimum degree four. This proves Theorem~\ref{eleven}.

The two restrictions on extending the last argument to long faces are different. Rounding their edge directions with a common offset need not preserve vector closure. Also a long face can supply the straight angle opposite a straight pair, avoiding the need for a high receiver. Thus the last two orders with long faces are outside the verification. Neither the existence of a graph of size 111 nor the sharpness of the asymptotic coefficient is asserted.


\begin{thebibliography}{9}\raggedright
\bibitem{BKM} K. B\"or\"oczky, G. Kert\'esz and E. Makai, Jr., The minimum area of a simple polygon with given side lengths, \emph{Period. Math. Hungar.} \textbf{39} (1999), 33--49.
\bibitem{FF} L. R. Ford, Jr. and D. R. Fulkerson, \emph{Flows in Networks}, Princeton University Press, Princeton, 1962.
\bibitem{KP} S. Kurz and R. Pinchasi, Regular matchstick graphs, \href{https://arxiv.org/abs/1401.4372}{arXiv:1401.4372} (2014).
\bibitem{WDV} M. Winkler, P. Dinkelacker and S. Vogel, New minimal $(4;n)$-regular matchstick graphs, \href{https://arxiv.org/abs/1604.07134v5}{arXiv:1604.07134v5} (2018).
\end{thebibliography}
\end{document}